\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,esint}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage{tcolorbox}
\usepackage{mathrsfs}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\avgint}{\mathop{\fint}}
\newcommand{\esssup}{\operatorname*{ess\,sup}}
\newcommand{\essinf}{\operatorname*{ess\,inf}}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathcal T}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\E}{\mathcal E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Qzero}{Q_0}

\newcommand{\AuthorName}{Nicola Bernini}

\title{\textbf{Toward a Coarse-Grained Harnack Theory for a Scalar Weighted $p$-Laplacian}\\[4pt]
\large A coefficient-level nonlinear extension}
\author{\AuthorName}
\date{5 December 2026}

\hypersetup{
  pdftitle={Toward a Coarse-Grained Harnack Theory for a Scalar Weighted p-Laplacian: A coefficient-level nonlinear extension},
  pdfauthor={\AuthorName}
}

\begin{document}
\maketitle

\begin{abstract}
We consider nonnegative weak solutions of
\[
 -\operatorname{div}\bigl(a(x)|Du|^{p-2}Du\bigr)=0,
 \qquad 1<p<\infty,
\]
where only $a,a^{-1/(p-1)}\in L^1$ are assumed microscopically.  We introduce scale-discounted maxima of the local averages of $a$ and its dual weight, and prove a unit-scale Harnack estimate under finiteness of their product.  The argument is a nonlinear $L^p$--$L^{p'}$ version of coarse-grained De Giorgi--Moser theory: triadic negative-Besov bounds for gradients and fluxes, a mesoscopic Caccioppoli inequality, reverse H\"older estimates, local boundedness, a logarithmic normalization, and a Bombieri--Giusti crossover.  A two-branch scale choice is necessary in the raw power Caccioppoli estimate; this branch is invisible in the final reverse H\"older inequality but is forced by the limit of small Moser powers.
\end{abstract}

\section{Main result}

Let
\[
 \Qzero:=\left(-\frac12,\frac12\right)^d,
 \qquad d\ge2,
\]
and let $\T_j(Q)$ be the triadic partition of a cube $Q$ into cubes of side length $3^{-j}\ell(Q)$.  For an integrable function $f$, write $(f)_P:=\avgint_P f$ and
\[
 c_r:=1-3^{-r},\qquad r>0.
\]
Set $p':=p/(p-1)$ and introduce
\begin{align}
 \Acal_s(a;Q)
 &:={c_s}\sum_{j=0}^{\infty}3^{-sj}
 \max_{P\in\T_j(Q)}(a)_P^{1/p}, \label{eq:As}\\
 \Bcal_t(a;Q)
 &:={c_t}\sum_{j=0}^{\infty}3^{-tj}
 \max_{P\in\T_j(Q)}
 \bigl(a^{-1/(p-1)}\bigr)_P^{1/p'}, \label{eq:Bt}\\
 \Kcal_{p;s,t}(a;Q)&:=\Acal_s(a;Q)\Bcal_t(a;Q). \label{eq:K}
\end{align}
For $a\equiv a_0$, both geometric series are normalized and $\Kcal_{p;s,t}=1$.

We use the energy space
\[
 \mathcal H^{1,p}_a(Q):=
 \overline{C^\infty(\overline Q)}^{\,\|u\|_{L^p(Q)}+\|a^{1/p}Du\|_{L^p(Q)}}.
\]
The assumption $a^{-1/(p-1)}\in L^1$ implies $\mathcal H^{1,p}_a(Q)\hookrightarrow W^{1,1}(Q)$; the assumption $a\in L^1$ makes the flux $a|Du|^{p-2}Du$ integrable.  A weak solution satisfies $\int_Q A(x,Du)\cdot D\varphi=0$ for every $\varphi\in C_c^\infty(Q)$; a weak subsolution satisfies the corresponding inequality $\le0$ for every nonnegative test function.

\begin{theorem}[Coefficient-level bounds]\label{thm:main}
Let $1<p<\infty$, $d\ge2$, and let $s,t\in(0,1)$ satisfy
\[
 \sigma:=1-s-t>0,
 \qquad p(1-t)<d. \tag{1.1}\label{eq:1.1}
\]
Assume $a>0$ almost everywhere,
\[
 a,\ a^{-1/(p-1)}\in L^1(\Qzero),
 \qquad \Kcal_{p;s,t}(a;\Qzero)<\infty. \tag{1.2}\label{eq:1.2}
\]
Then the following conclusions hold with constants depending only on $d,p,s,t$.

\begin{enumerate}[label=\textup{(\roman*)}]
\item Every weak subsolution satisfies
\[
 \esssup_{\frac12\Qzero}u
 \le C\,\Kcal_{p;s,t}(a;\Qzero)^{\,d/(p\sigma)}
 \|u_+\|_{\underline L^p(\Qzero)}. \tag{1.3}\label{eq:1.3}
\]
\item Every nonnegative weak solution satisfies
\[
 \esssup_{\frac18\Qzero}u
 \le \exp\!\left[C\Kcal_{p;s,t}(a;\Qzero)\right]
 \essinf_{\frac18\Qzero}u. \tag{1.4}\label{eq:1.4}
\]
\end{enumerate}
Here $\|f\|_{\underline L^p(U)}=(\avgint_U|f|^p)^{1/p}$.
\end{theorem}

The estimate is unit-scale: $\Kcal$ can deteriorate on smaller cubes. The theorem concerns the completion space above and does not identify it with a larger distribution-defined weighted Sobolev space.

\begin{remark}[Basic normalization]
Each level maximum dominates the average on $Q$. Thus $\Kcal\ge (a)_Q^{1/p}(a^{-1/(p-1)})_Q^{1/p'}\ge1$ by H\"older.
\end{remark}

\paragraph{Relation to the linear theorem.}
When $p=2$, \cite[Theorem~1.2 and equations (2.33), (2.36)--(2.37)]{AADKM2026}
already imply the Harnack bound: the scalar coefficient $a I$ gives effective upper and inverse-lower bounds by $(a)_P$ and $(a^{-1})_P$, respectively, so their square-root ellipticity ratio is at most $\Acal_s\Bcal_t$. The contribution here is the coefficient-level argument for $p\ne2$, not a new linear conclusion or a general nonlinear effective-response theory.

\section{Triadic functional inequalities}

This section records the analytic statements used in the PDE proof.  They are $L^p$ analogues of the $L^2$ triadic Besov estimates in \cite{AADKM2026}.  The first point is to fix the scaling convention unambiguously.

For a cube $Q$, let $\mathbb E_j^Q f$ denote conditional expectation onto the triadic partition $\T_j(Q)$.  We use the \emph{affine-pullback} norms
\begin{align}
 \|F\|_{\mathfrak B^{-r}_{q,1}(Q)}
 &:=c_r\sum_{j\ge0}3^{-rj}
 \|\mathbb E_j^Q F\|_{\underline L^q(Q)}, \tag{2.0a}\label{eq:2.0a}\\
 \|g\|_{\mathfrak B^r_{q,\infty}(Q)}
 &:=\|g\|_{\underline L^q(Q)}
 +\sup_{j\ge0}3^{rj}
 \|g-\mathbb E_j^Qg\|_{\underline L^q(Q)}. \tag{2.0b}\label{eq:2.0b}
\end{align}
Thus these norms are exactly the unit-cube norms of the pullbacks under an affine map from the unit cube to $Q$; no side-length power is hidden in their definition.  We also set
\[
 \|g\|_{\operatorname{Lip}_1(Q)}
 :=\|g\|_{L^\infty(Q)}+\ell(Q)\|Dg\|_{L^\infty(Q)}.
\]
The dimensionful source convention is recovered by multiplying the negative norm by $\ell(Q)^r$ and the positive norm by $\ell(Q)^{-r}$.  The duality, Sobolev, and coefficient estimates below translate exactly under this conversion; our product estimate is written in a slightly weaker scale-adapted Lipschitz form that is sufficient for the mesoscopic argument.  

\begin{lemma}[Triadic duality]\label{lem:duality}
Let $1<q<\infty$, $r\in(0,1]$, and $F\in L^1(Q)$. Assume that $F\cdot g$ is integrable and $\int_Q F\cdot\mathbb E_j g\to\int_Q F\cdot g$. Then
\[
 \left|\avgint_Q F\cdot g\right|
 \le C(d,q,r)
 \|F\|_{\mathfrak B^{-r}_{q',1}(Q)}
 \|g\|_{\mathfrak B^r_{q,\infty}(Q)}. \tag{2.1}\label{eq:2.1}
\]
\end{lemma}

\begin{proof}
After affine pullback, work on the unit cube.  Expand
\[
 g=\mathbb E_0g+\sum_{j\ge0}(\mathbb E_{j+1}g-\mathbb E_jg).
\]
For continuous $g$ on $\overline Q$ the assumed convergence follows from uniform convergence of the martingale approximations. More generally the same proof applies to the actual integral whenever $\int F\cdot\mathbb E_j g\to\int F\cdot g$. A martingale difference at level $j+1$ is constant on level-$(j+1)$ cubes and has zero mean on every level-$j$ cube, hence
\[
 \avgint_Q F(\mathbb E_{j+1}g-\mathbb E_jg)
 =\avgint_Q \mathbb E_{j+1}F(\mathbb E_{j+1}g-\mathbb E_jg).
\]
H\"older's inequality and
$\|\mathbb E_{j+1}g-\mathbb E_jg\|_q\le C3^{-rj}\|g\|_{\mathfrak B^r_{q,\infty}}$
then give a summable series; the mean term is the $j=0$ contribution.
\end{proof}

\begin{lemma}[Triadic reconstruction and product estimate]\label{lem:product}
Let $0<r<1$ and $1<q<\infty$.  For $v\in W^{1,1}(Q)$ with finite right-hand side,
\begin{align}
 \|v-(v)_Q\|_{\mathfrak B^r_{q,\infty}(Q)}
 &\le C\ell(Q)\|Dv\|_{\mathfrak B^{-(1-r)}_{q,1}(Q)}, \tag{2.2}\label{eq:2.2}\\
 \|(v-(v)_Q)D\eta\|_{\mathfrak B^r_{q,\infty}(Q)}
 &\le C\ell(Q)\|D\eta\|_{\operatorname{Lip}_1(Q)}
 \|Dv\|_{\mathfrak B^{-(1-r)}_{q,1}(Q)}. \tag{2.3}\label{eq:2.3}
\end{align}
\end{lemma}

\begin{proof}
By affine rescaling, take $Q$ to be the unit cube.  Fix $k\ge0$ and $P\in\T_k(Q)$.  Use the $t=1$ case of Lemma~\ref{lem:sobolev} below, whose proof uses only Lemma~\ref{lem:duality} and not the reconstruction estimate. Applied on $P$, it gives
\[
 \|v-(v)_P\|_{\underline L^q(P)}
 \le C\sum_{m\ge k}3^{-m}
 \|\mathbb E_m^Q Dv\|_{\underline L^q(P)}. \tag{2.2a}\label{eq:2.2a}
\]
Taking the discrete $\ell^q$ norm over $P\in\T_k(Q)$ and using Minkowski,
\[
 \|v-\mathbb E_kv\|_{\underline L^q(Q)}
 \le C\sum_{m\ge k}3^{-m}
 \|\mathbb E_mDv\|_{\underline L^q(Q)}.
\]
Multiplication by $3^{rk}$, followed by the supremum in $k$, proves the unit-cube estimate.  Pulling back from a general cube contributes the single factor $\ell(Q)$ in \eqref{eq:2.2}.

For the product estimate, put $f=v-(v)_Q$ and $g=D\eta$.  On the unit cube, the cube-wise decomposition
\[
 \|fg-(fg)_P\|_{\underline L^q(P)}
 \le C\|g\|_{\infty}\|f-f_P\|_{\underline L^q(P)}
 +C\|f\|_{\underline L^q(P)}\|g-g_P\|_{\infty}
\]
and $\|g-g_P\|_\infty\le C\ell(P)\|Dg\|_\infty$ yield
\[
 \|fg\|_{\mathfrak B^r_{q,\infty}}
 \le C\bigl(\|g\|_\infty\|f\|_{\mathfrak B^r_{q,\infty}}
 +\|Dg\|_\infty\|f\|_{\underline L^q}\bigr).
\]
After affine pullback to a cube of side $\ell(Q)$, the derivative term becomes $\ell(Q)\|Dg\|_\infty$.  Applying \eqref{eq:2.2} to both terms gives \eqref{eq:2.3}.
\end{proof}

\begin{lemma}[Coarse Sobolev--Poincar\'e]\label{lem:sobolev}
Assume $p(1-t)<d$ and set
\[
 p_t^*:=\frac{dp}{d-p(1-t)}.
\]
Then
\[
 \|v-(v)_Q\|_{\underline L^{p_t^*}(Q)}
 \le C\ell(Q)
 \|Dv\|_{\mathfrak B^{-t}_{p,1}(Q)}. \tag{2.4}\label{eq:2.4}
\]
The endpoint $t=1$ is included, with $p_1^*=p$.
\end{lemma}

\begin{proof}
It is enough to work on the unit cube and with $(v)_Q=0$.  Put $q=p_t^*$.  For $\varphi\in C_c^\infty(Q)$ set $f=\varphi-(\varphi)_Q$. Then $\|f\|_{q'}\le2\|\varphi\|_{q'}$, and $f$ is constant near the boundary, so its even periodic extension is smooth. Since $v$ has zero mean, $\int_Q vf=\int_Q v\varphi$. Bounding this functional on $C_c^\infty(Q)$ in the $L^{q'}$ norm and extending by density proves $v\in L^q$ without assuming it at the outset. Even-periodically extend $f$ to the torus of period $2Q$ and let $\psi$ be the mean-zero periodic solution of $-\Delta\psi=f$.  Reflection symmetry and uniqueness imply the Neumann condition on the faces of $Q$, while periodic Calder\'on--Zygmund theory gives
\[
 \|D\psi\|_{W^{1,q'}(Q)}\le C\|f\|_{L^{q'}(Q)}.
\]
The exponent identity
\[
 \frac1{q'}=\frac1{p'}+\frac{1-t}{d}
\]
and the cube Sobolev--Poincar\'e inequality give
$\|D\psi-\mathbb E_jD\psi\|_{p'}\le C3^{-tj}\|D^2\psi\|_{q'}$:
apply the unnormalized inequality on each cell and use
$\ell^{q'}\hookrightarrow\ell^{p'}$. Including the mean term gives the full norm
$\|D\psi\|_{\mathfrak B^t_{p',\infty}(Q)}\le C\|f\|_{q'}$. By the Neumann condition and Lemma~\ref{lem:duality},
\[
 \left|\avgint_Q v\varphi\right|
 =\left|\avgint_Q vf\right|
 =\left|\avgint_Q Dv\cdot D\psi\right|
 \le C\|Dv\|_{\mathfrak B^{-t}_{p,1}(Q)}\|f\|_{q'}.
\]
Use $\|f\|_{q'}\le2\|\varphi\|_{q'}$ and take the supremum over $\varphi\in C_c^\infty(Q)$ with $\|\varphi\|_{q'}\le1$ to obtain the unit-cube estimate.  Under the affine map $y\mapsto x_Q+\ell(Q)y$, one has $D_y(v\circ T_Q)=\ell(Q)(Dv)\circ T_Q$, which gives the factor $\ell(Q)$ in \eqref{eq:2.4}.  At $t=1$ the same proof uses the endpoint cube-wise Poincar\'e/Besov estimate.
\end{proof}

\begin{lemma}[Coefficient control of the weak norms]\label{lem:coeff}
Let
\[
 A(x,z):=a(x)|z|^{p-2}z,
 \qquad \E_Q(v):=\avgint_Qa|Dv|^p.
\]
For every $r\in(0,1]$,
\begin{align}
 \|Dv\|_{\mathfrak B^{-r}_{p,1}(Q)}
 &\le C\Bcal_r(a;Q)\E_Q(v)^{1/p}, \tag{2.5}\label{eq:2.5}\\
 \|A(x,Dv)\|_{\mathfrak B^{-r}_{p',1}(Q)}
 &\le C\Acal_r(a;Q)\E_Q(v)^{1/p'}. \tag{2.6}\label{eq:2.6}
\end{align}
Moreover, if $P\in\T_h(Q)$, then
\begin{align}
 \Acal_s(a;P)&\le 3^{sh}\Acal_s(a;Q),\tag{2.7}\label{eq:2.7}\\
 \Acal_1(a;P)&\le C(s)3^{sh}\Acal_s(a;Q),\tag{2.8}\label{eq:2.8}\\
 \Bcal_{1-s}(a;P)&\le C(s,t)3^{th}\Bcal_t(a;Q).\tag{2.9}\label{eq:2.9}
\end{align}
In particular,
\[
 \Acal_s(a;P)\Bcal_{1-s}(a;P)
 \le C(s,t)3^{(s+t)h}\Kcal_{p;s,t}(a;Q). \tag{2.10}\label{eq:2.10}
\]
\end{lemma}

\begin{proof}
On each triadic cube $P$, weighted H\"older gives
\begin{align*}
 |(Dv)_P|
 &\le \bigl(a^{-1/(p-1)}\bigr)_P^{1/p'}
 \left(\avgint_Pa|Dv|^p\right)^{1/p},\\
 |(A(x,Dv))_P|
 &\le (a)_P^{1/p}
 \left(\avgint_Pa|Dv|^p\right)^{1/p'}.
\end{align*}
Take the discrete $\ell^p$ or $\ell^{p'}$ norm over each partition and sum over levels.  For the scale relations, the descendants of $P$ at depth $j$ are descendants of $Q$ at depth $h+j$; shifting the geometric series gives \eqref{eq:2.7}.  The inequalities
$3^{-\ell}\le3^{-(1-s)h}3^{-s\ell}$ and
$3^{-(1-s)\ell}\le3^{-\sigma h}3^{-t\ell}$ for $\ell\ge h$ give \eqref{eq:2.8}--\eqref{eq:2.9}.
\end{proof}

\subsection{Energy-space chain rule and extended testing}

Let $\mathcal H^{1,p}_{a,0}(Q)$ be the closure of $C_c^\infty(Q)$ in the energy norm.  The following lemma removes the main admissibility gap left open in v0.2.  It is the direct $L^p$ analogue of Appendix~B in \cite{AADKM2026}.

\begin{lemma}[Chain rule]\label{lem:chain}
Let $F\in C^\infty(\mathbb R)$ with $F'\in L^\infty(\mathbb R)$.  If $u\in\mathcal H^{1,p}_a(Q)$, then $F(u)\in\mathcal H^{1,p}_a(Q)$ and
\[
 D(F(u))=F'(u)Du\qquad\text{a.e.} \tag{2.11}\label{eq:2.11}
\]
The same conclusion holds for the usual piecewise affine Lipschitz truncations, including $(u-k)_+$.
\end{lemma}

\begin{proof}
Choose smooth $u_m\to u$ in $\mathcal H^{1,p}_a$.  The Lipschitz bound gives convergence of $F(u_m)$ in $L^p$.  Moreover,
\[
 F'(u_m)Du_m-F'(u)Du
 =F'(u_m)(Du_m-Du)+(F'(u_m)-F'(u))Du.
\]
The first term converges in weighted $L^p$.  After taking an a.e. convergent subsequence, the second converges by dominated convergence against the integrable density $a|Du|^p$.  The identification of the distributional derivative uses $a^{-1/(p-1)}\in L^1$ and weighted H\"older. In particular, if $u_m\to0$ in $L^p$ and $a^{1/p}Du_m\to V$ in $L^p$, then $Du_m\to a^{-1/p}V$ in $L^1$, hence $V=0$. This realizes the completion as a closed graph in the product of the two $L^p$ spaces. For a piecewise affine truncation take smooth approximations with uniformly bounded derivatives that converge away from the breakpoints. The gradient $Du$ vanishes almost everywhere on each breakpoint level set, so dominated convergence and closedness give the result.
\end{proof}

\begin{lemma}[Weighted value estimate and admissible tests]\label{lem:testing}
Write $A=\Acal_s(a;\Qzero)$, $B=\Bcal_t(a;\Qzero)$ and $K=AB$. For $g\in\mathcal H^{1,p}_a(\Qzero)$,
\[
  \|g\|_{L^p(a\,dx)}\le C A\|g\|_{L^p}+C K\|a^{1/p}Dg\|_{L^p}.
\]
If $\eta\in C_c^\infty(\Qzero)$, then $\eta g\in\mathcal H^{1,p}_{a,0}$. For a solution it is an admissible test; for a subsolution it is admissible whenever $\eta,g\ge0$.
\end{lemma}

\begin{proof}
The reconstruction estimate \eqref{eq:2.2} with $r=1-t$ and \eqref{eq:2.5} give
$\|g-\mathbb E_jg\|_p\le C3^{-(1-t)j}B\|a^{1/p}Dg\|_p$.
The increment $\Delta_jg=\mathbb E_{j+1}g-\mathbb E_jg$ is constant on depth-$(j+1)$ cells, so
\[
 \|\Delta_jg\|_{L^p(a\,dx)}
 \le \max_{P\in\T_{j+1}}(a)_P^{1/p}\|\Delta_jg\|_p
 \le C3^{-\sigma j} K\|a^{1/p}Dg\|_p.
\]
The mean term has weighted norm at most $c_s^{-1}A\|g\|_p$. The sum converges in $L^p(a\,dx)$ and the martingale approximations converge almost everywhere to $g$; the two limits agree because $a$ is finite and positive almost everywhere. This proves the weighted value estimate. By the Leibniz rule, multiplication by $\eta$ is continuous in the energy norm. Take $g_m\in C^\infty(\overline{\Qzero})$ converging to $g$ in $\mathcal H^{1,p}_a(\Qzero)$. Then $\eta g_m$ converges to $\eta g$ in the zero-boundary completion, and the flux pairs continuously with its weighted gradient.

For $g\ge0$, let $F_h$ be smooth nonnegative approximations of the positive part, with $0\le F_h'\le1$, $F_h=0$ on $(-\infty,0]$, and $F_h(r)\to r_+$ and $F_h'(r)\to1$ for $r>0$ as $h\downarrow0$. Since $Dg=0$ almost everywhere on $\{g=0\}$, dominated convergence gives $F_h(g)\to g$ in the energy norm. For each fixed $h$, apply Lemma~\ref{lem:chain} along a subsequence of the same $g_m$ to obtain $F_h(g_m)\to F_h(g)$ in energy. Choose $h\downarrow0$ and then $m=m(h)$ along that subsequence so that the approximation error tends to zero. When $\eta\ge0$, the resulting $\eta F_h(g_{m(h)})$ are nonnegative, smooth and compactly supported. The subsolution inequality passes to the limit by weighted H\"older.

We also record actual-integral convergence for the local pairings below. If $P\in\T_k(\Qzero)$, reindexing the descendants gives
\[
 \Acal_s(a;P)\le3^{sk}A,\qquad \Bcal_t(a;P)\le3^{tk}B.
\]
For $w\in\mathfrak B^r_{p,\infty}(P)$ with $r>s$, the same estimate on the martingale increments gives a summable factor $3^{-(r-s)j}$ on $P$; hence $\mathbb E_j^P w\to w$ in $L^p(a\,dx;P)$. In particular $w=(v-(v)_P)D\eta$ has this convergence by \eqref{eq:2.3} at $r=1-t>s$ and the coefficient bound \eqref{eq:2.5} on $P$. Weighted H\"older bounds the flux pairing error by
\[
 \left|\int_P A(x,Dv)\cdot(w-\mathbb E_j^P w)\right|
 \le \|a^{1/p}Dv\|_{L^p(P)}^{p-1}\|w-\mathbb E_j^P w\|_{L^p(a\,dx;P)}\longrightarrow0.
\]
This establishes the proviso in Lemma~\ref{lem:duality}. The quantitative pairing bound uses \eqref{eq:2.1} and \eqref{eq:2.3} at $r=s$, not $r=1-t$; its gradient norm has index $-(1-s)$.
\end{proof}

\section{The logarithmic estimate}

Let $u_\epsilon=u+\epsilon$ and $z=\log u_\epsilon$.  The map $r\mapsto(r+\epsilon)^{1-p}$ has bounded derivative on $[0,\infty)$, so Lemmas~\ref{lem:chain}--\ref{lem:testing} justify the logarithmic test without an a priori upper bound.  Local boundedness is used only later, for positive powers.

Testing the equation with $u_\epsilon^{1-p}\eta$ gives the exact identity
\[
 (p-1)\int\eta\,a|Dz|^p
 =\int A(x,Dz)\cdot D\eta. \tag{3.1}\label{eq:3.1}
\]
There is no linearization and no error term.

\begin{proposition}[Coarse logarithmic Caccioppoli]\label{prop:log}
Under the standing hypotheses of Theorem~\ref{thm:main}, for every nonnegative weak solution and every $\epsilon>0$,
\[
 \|a^{1/p}D\log (u+\epsilon)\|_{\underline L^p(\frac12\Qzero)}
 \le C(d,p,s)\Acal_s(a;\Qzero). \tag{3.2}\label{eq:3.2}
\]
Consequently,
\[
 \|\log (u+\epsilon)-(\log (u+\epsilon))_{\frac13\Qzero}\|_{\underline L^{p_t^*}(\frac13\Qzero)}
 \le C(d,p,s,t)\Kcal_{p;s,t}(a;\Qzero). \tag{3.3}\label{eq:3.3}
\]
The constants are independent of $\epsilon$.
\end{proposition}

\begin{proof}
For $1/2\le r_1<r_2\le1$, choose $k$ so that $3^{-k}\le r_2-r_1<3^{-k+1}$. Take a nonnegative cutoff equal to one on $r_1\Qzero$ and supported in $((r_1+r_2)/2)\Qzero$, with derivatives of orders one and two bounded by $C3^k$ and $C3^{2k}$. Use all depth-$h$ cells meeting its gradient support, where $h=k+4$; each lies in $r_2\Qzero$.  In the affine-pullback convention, $\|D\eta\|_{\mathfrak B^1_{p,\infty}(P)}\lesssim3^k$.  On every mesoscopic cube, Lemmas~\ref{lem:duality} and \ref{lem:coeff} with $r=1$ give
\[
 \left|\avgint_P A(x,Dz)\cdot D\eta\right|
 \le C3^{k+sh}\Acal_s(a;\Qzero)\E_P(z)^{1/p'}.
\]
After summing the cubes and applying Young's inequality,
\begin{align*}
 G(r_1)&\le\frac12G(r_2)
 +C\Acal_s(a;\Qzero)^p(r_2-r_1)^{-p(1+s)}.
\end{align*}
Here $G(r)=\int_{r\Qzero}a|Dz|^p$. Iterate on $r_j=1-\frac12\lambda^j$ with $2^{-1/(p(1+s))}<\lambda<1$. The sum of the errors is bounded by $C\Acal_s(a;\Qzero)^p$, and the remainder $2^{-j}G(r_j)$ tends to zero by the finite energy of $z$. This proves \eqref{eq:3.2}.  Apply Lemmas~\ref{lem:sobolev} and \ref{lem:coeff} to $z-(z)_{\frac13\Qzero}$ to obtain \eqref{eq:3.3}.
\end{proof}

\section{Power transforms and the necessary two-branch estimate}

Let $\beta\in\R\setminus\{0,p-1\}$ and set
\[
 v_\beta:=u^{\beta/p},
 \qquad
 K_\beta:=\frac{|\beta|}{p|\beta-(p-1)|}. \tag{4.1}\label{eq:4.1}
\]
Define
\[
 \Phi_\beta(r):=\frac{(|\beta|/p)^p}{\beta-p+1}r^{\beta-p+1}.
\]
A direct calculation gives
\[
 \Phi_\beta'(r)=\left|\frac{\dd}{\dd r}r^{\beta/p}\right|^p
\]
and the exact testing identity
\[
 \int\eta\,a|Dv_\beta|^p
 =-\frac{\beta}{p(\beta-p+1)}
 \int v_\beta A(x,Dv_\beta)\cdot D\eta. \tag{4.2}\label{eq:4.2}
\]
The exceptional exponent $\beta=p-1$ is the point at which the primitive $\Phi_\beta$ becomes logarithmic.

\begin{proposition}[Corrected mesoscopic power Caccioppoli]\label{prop:power}
Let $\sigma=1-s-t>0$ and
\[
 \alpha:=\frac{s+\sigma}{\sigma}
 =\frac{1-t}{1-s-t}>1. \tag{4.3}\label{eq:4.3}
\]
For $1/8\le r_1<r_2\le1$,
\begin{align}
 \|a^{1/p}Dv_\beta\|_{\underline L^p(r_1\Qzero)}
 \le{}&C\Acal_s(a;\Qzero)
 \left[
 \frac{K_\beta}{(r_2-r_1)^{1+s}}
 +\frac{K_\beta^\alpha\Kcal_{p;s,t}(a;\Qzero)^{s/\sigma}}
 {(r_2-r_1)^\alpha}
 \right]
 \|v_\beta\|_{\underline L^p(r_2\Qzero)}. \tag{4.4}\label{eq:4.4}
\end{align}
The same estimate holds for $v=(u-k)_+$ with $K_\beta$ replaced by $1$.
\end{proposition}

For the power statement assume $u$ is bounded above and separated from zero on $r_2\Qzero$, and extend the scalar maps smoothly, with bounded derivatives, off its essential range there. For truncations use $g=v=(u-k)_+$ directly in Lemma~\ref{lem:testing}; the weak inequality gives
$\int\eta a|Dv|^p\le-\int v A(x,Dv)\cdot D\eta$
since $Dv=Du$ on $\{u>k\}$ and $v=0$ elsewhere.

\begin{proof}
Write $\delta=r_2-r_1$ and choose $k$ so that $3^{-k}\le\delta<3^{-k+1}$. Use a cutoff equal to one on $r_1\Qzero$, supported in $((r_1+r_2)/2)\Qzero$, with $|D^i\eta|\le C3^{ik}$ for $i=1,2$. Take all whole depth-$h$ cells meeting $\operatorname{supp}D\eta$; if $h\ge k+4$ they lie in $r_2\Qzero$.  On each $P$ split
\[
 v_\beta=(v_\beta-(v_\beta)_P)+(v_\beta)_P.
\]
For the oscillating term, Lemmas~\ref{lem:duality}, \ref{lem:product}, and \ref{lem:coeff} give a factor
\[
 \underbrace{3^{-h}}_{\ell(P)}
 \underbrace{\|D\eta\|_{\operatorname{Lip}_1(P)}}_{\lesssim 3^k}
 \Acal_s(a;P)\Bcal_{1-s}(a;P)
 \lesssim 3^{k-h}\Acal_s(a;P)\Bcal_{1-s}(a;P)
 \le C3^{k-\sigma h}\Kcal_{p;s,t}(a;\Qzero),
\]
where \eqref{eq:2.10} and $\sigma=1-s-t$ were used.  For the cube-average term, the $r=1$ flux estimate and \eqref{eq:2.8} give the factor $C3^{k+sh}\Acal_s(a;\Qzero)$.  Summing the partition by discrete H\"older therefore yields
\begin{align}
 \left|\int v_\beta A(x,Dv_\beta)\cdot D\eta\right|
 \le{}&C3^{k-\sigma h}\Kcal_{p;s,t}
 \int_{r_2\Qzero}a|Dv_\beta|^p \notag\\
 &+C3^{k+sh}\Acal_s
 \|v_\beta\|_{L^p(r_2\Qzero)}
 \left(\int_{r_2\Qzero}a|Dv_\beta|^p\right)^{1/p'}. \tag{4.5}\label{eq:4.5}
\end{align}
Insert this in \eqref{eq:4.2}.  The scale must satisfy the independent geometric and absorption constraints
\[
 h\ge k+4,
 \qquad
 CK_\beta3^{k-\sigma h}\Kcal_{p;s,t}\le\frac14. \tag{4.6}\label{eq:4.6}
\]
Choose the smallest integer satisfying both, equivalently
\[
 h=\max\{k+4,h_{\rm abs}\},
 \qquad
 3^{\sigma h_{\rm abs}}\simeq
 \max\{1,CK_\beta\Kcal_{p;s,t}3^k\}.
\]
After absorption and Young's inequality,
\[
 X(r_1)^p\le\frac12X(r_2)^p
 +C\bigl(K_\beta3^{k+sh}\Acal_sY(r_2)\bigr)^p,
\]
where $X(r)=\|a^{1/p}Dv_\beta\|_{L^p(r\Qzero)}$ and
$Y(r)=\|v_\beta\|_{L^p(r\Qzero)}$. For a fixed outer radius $R$, bound $Y(r)\le Y(R)$ for $r\in[1/8,R]$. Iterate the recurrence on $r_j=R-(R-r_1)\lambda^j$, $j\ge0$, with $2^{-1/(p\max\{1+s,\alpha\})}<\lambda<1$. Both geometric series converge, and $2^{-j}X(r_j)^p\to0$ by finite energy on $R\Qzero$. Taking roots and using $r_1\ge1/8$ to convert to averaged norms gives the desired bound.

If $h=k+4$, then
\[
 K_\beta3^{k+sh}\le C K_\beta\delta^{-(1+s)}.
\]
If $h=h_{\rm abs}$, then
\[
 K_\beta3^{k+sh}
 \le C\delta^{-\alpha}K_\beta^\alpha
 \Kcal_{p;s,t}^{s/\sigma},
 \qquad \alpha=1+\frac{s}{\sigma}.
\]
These are the two terms displayed in \eqref{eq:4.4}.  Keeping their different radius powers is useful: the linear branch has the sharper exponent $1+s$, while only the absorption-optimized branch carries the exponent $\alpha$.
\end{proof}

\begin{remark}[Small-power sanity check]\label{rem:smallpower}
A raw Caccioppoli estimate containing only the $K_\beta^\alpha$ branch cannot be uniform as $\beta\to0$.  For $a\equiv1$ and a nonconstant positive harmonic function, for example $u(x)=2+x_1$ on a small cube,
\[
 \|D(u^{\beta/2})\|_2\asymp |\beta|,
 \qquad \beta\to0.
\]
Since $\alpha>1$, a bound by $C|\beta|^\alpha\|u^{\beta/2}\|_2$ is impossible.  The compulsory geometric constraint $h\ge k+4$ supplies the missing linear branch.  The final reverse H\"older estimate below is unchanged because its leading ``$1+$'' absorbs that branch after localization.

The two scale constraints appear also in the proof of \cite[Proposition~3.3]{AADKM2026}. The distinction concerns the raw small-power estimate; the leading $1+$ in the reverse-moment estimate absorbs the additional branch.
\end{remark}

\section{Reverse H\"older and local boundedness}

Set
\[
 \chi:=\frac{p_t^*}{p}
 =\frac{d}{d-p(1-t)}>1. \tag{5.1}\label{eq:5.1}
\]

\begin{proposition}[Power reverse H\"older]\label{prop:RH}
For $\beta\ne0,p-1$ and $1/8\le r_1<r_2\le1$,
\[
 \|u^{\beta/p}\|_{\underline L^{p\chi}(r_1\Qzero)}
 \le
 \frac{C}{(r_2-r_1)^{d/p}}
 \left[1+
 \left(\frac{CK_\beta\Kcal_{p;s,t}}{r_2-r_1}\right)^\alpha
 \right]
 \|u^{\beta/p}\|_{\underline L^p(r_2\Qzero)}. \tag{5.2}\label{eq:5.2}
\]
For $v=(u-k)_+$,
\[
 \|v\|_{\underline L^{p\chi}(r_1\Qzero)}
 \le
 \frac{C}{(r_2-r_1)^{d/p}}
 \left[1+
 \left(\frac{C\Kcal_{p;s,t}}{r_2-r_1}\right)^\alpha
 \right]
 \|v\|_{\underline L^p(r_2\Qzero)}. \tag{5.3}\label{eq:5.3}
\]
\end{proposition}

\begin{proof}
Set $\delta=r_2-r_1$ and $R=(r_1+r_2)/2$. Take all cells in a single depth-$h$ partition of $\Qzero$ that intersect $r_1\Qzero$, with side $L=3^{-h}$ chosen comparable to $\delta$ but $L<\delta/8$. The cells are disjoint up to null sets and lie in $R\Qzero$. Apply \eqref{eq:2.4} and \eqref{eq:2.5} on each whole cell $P$. The descendant bound $\Bcal_t(a;P)\le3^{th}B$ gives, in unnormalized norms,
\[
 \|v\|_{L^{p\chi}(P)}
 \le C L^{-(1-t)}\|v\|_{L^p(P)}+CB\|a^{1/p}Dv\|_{L^p(P)}.
\]
Indeed $d(1/p-1/(p\chi))=1-t$ and the gradient factor is $L^{1-(1-t)}3^{th}=1$.
Sum using $\ell^p\hookrightarrow\ell^{p\chi}$. Then use \eqref{eq:4.4} on $R\Qzero\subset r_2\Qzero$. The three coefficients are bounded by $C(\delta^{-(1-t)}+\delta^{-s}x+x^\alpha)$ with $x=K_\beta K/\delta$, or $x=K/\delta$ for a truncation. Since $s<1-t<d/p$ and $x\le1+x^\alpha$, this proves the stated estimates. No enlarged cell or shifted triadic grid is needed.
\end{proof}

To see the quantitative De Giorgi iteration, let $r_j=1/2+2^{-j-1}$, $k_j=M(1-2^{-j})$, and
$Y_j=\int_{r_j\Qzero}(u-k_j)_+^p$. Put $\delta_{\mathrm{DG}}=1-1/\chi=p(1-t)/d$.
The measure of $\{u>k_{j+1}\}\cap r_{j+1}\Qzero$ is bounded by $(2^{j+1}/M)^pY_j$. Combining H\"older and \eqref{eq:5.3}, and using $K\ge1$, gives
\[
 Y_{j+1}\le C b^j K^{p\alpha}M^{-p\delta_{\mathrm{DG}}}Y_j^{1+\delta_{\mathrm{DG}}}
\]
for a structural $b>1$. If $Y_0>0$, set $Z_j=Y_j/Y_0$ and choose $M=C_0K^{\alpha/\delta_{\mathrm{DG}}}Y_0^{1/p}$ so the recurrence for $Z_j$ has coefficient at most $b^{-1/\delta_{\mathrm{DG}}}b^j$. Induction yields $Z_j\le b^{-j/\delta_{\mathrm{DG}}}$. The case $Y_0=0$ is immediate. Therefore $u\le M$ on $\Qzero/2$, and $\alpha/\delta_{\mathrm{DG}}=d/(p\sigma)$.

\section{Moser iteration and the Harnack closure}
By local boundedness, the nonnegative solution $u$ is bounded on $\Qzero/2$. Apply the power estimates to $u_\epsilon=u+\epsilon$ on cubes of radii at most $1/3$, inside the bounded range. Let $\omega_j=(p-1)\chi^{j-1/2}$ for $j\in\mathbb Z$. Set $\beta_*=c/K$ with $c$ structural and small, and let $\beta_0$ be the largest element of this lattice no greater than $\beta_*$, so that $\beta_*/\chi<\beta_0\le\beta_*$.
With $m=(\log u_\epsilon)_{\Qzero/3}$, define $w=\exp[\beta_0(\log u_\epsilon-m)]$. By \eqref{eq:3.3},
\[
 \int_{\Qzero/3}|\log w|\,dx\le C.
\]
The same bound applies to $\log w^{-1}$. Each $f\in\{w,w^{-1}\}$ is bounded and strictly positive on $\Qzero/3$ for fixed $\epsilon$.

\subsection{Uniform reverse moments}
For every $q\in(0,1]$ choose the largest lattice point $b\le q\beta_0$. Let $b_j=b\chi^j$, $j\ge0$. Every $b_j$ stays a fixed relative distance (depending only on $\chi$) from $p-1$, so $K_{b_j}+K_{-b_j}\le Cb_j$ and
$K_{\pm b_j}K\le Cq\chi^j$. Apply \eqref{eq:5.2} on the decreasing radii
$R_j=r+(R-r)2^{-j}$ for $1/8\le r<R\le1/3$. With $\zeta_j=b_j/\beta_0$ this gives
\[
 \|f\|_{\underline L^{\zeta_{j+1}}(R_{j+1}\Qzero)}
 \le \left[
 C((R-r)2^{-j-1})^{-d/p}
 \left(1+\left(\frac{Cq\chi^j}{(R-r)2^{-j-1}}\right)^\alpha\right)
 \right]^{p/\zeta_j}
 \|f\|_{\underline L^{\zeta_j}(R_j\Qzero)} .
\]
Here $\zeta_0\in(q/\chi,q]$. Since $q\le1$ and
$\sum_{j\ge0}(1+j)\chi^{-j}<\infty$, the product is at most
$[C(R-r)^{-N}]^{1/q}$ for structural $C,N$. By monotonicity of normalized moments and the limit as $\zeta_j\to\infty$ on $r\Qzero$,
\[
 \esssup_{r\Qzero} f
 \le [C(R-r)^{-N}]^{1/q}\|f\|_{\underline L^q(R\Qzero)},
 \qquad 0<q\le1. \tag{6.1}\label{eq:6.1}
\]
All constants are independent of $K$ and $\epsilon$.

\subsection{Logarithmic crossover}
For clarity, we give the short logarithmic-tail argument behind the Bombieri--Giusti step \cite{BG1972}. Set $S(R)=\max\{0,\log\esssup_{R\Qzero}f\}$. Since all radii are at least $1/8$, the normalized measure of $\{\log f>S/2\}$ in $R\Qzero$ is at most $D/S$ for some structural $D\ge1$ and every $S>0$. Splitting the moment at $S/2$, for $S=S(R)>0$ we obtain
\[
 \avgint_{R\Qzero} f^q \le e^{qS/2}+(D/S)e^{qS}.
\]
If $S$ exceeds a sufficiently large structural threshold, choose $q=2\log(S/D)/S\in(0,1]$. The two terms on the right are equal. By \eqref{eq:6.1},
\[
 S(r)\le S/2+\frac{S\log(2C(R-r)^{-N})}{2\log(S/D)}.
\]
In particular $S(r)\le 3S(R)/4$ if
$S(R)\ge C_1(R-r)^{-2N}$ with $C_1$ sufficiently large. In the complementary case monotonicity bounds $S(r)$ by the threshold itself. Thus in all cases
\[
 S(r)\le \tfrac34 S(R)+C_1(R-r)^{-2N}.
\]
Take increasing radii $r_0=1/8$ and $r_{j+1}-r_j=c_0(j+1)^{-2}$ with limit $1/4$. Iteration gives $S(1/8)\le C$: the series $\sum_{j\ge0}(3/4)^j(j+1)^{4N}$ converges, and the final remainder vanishes because $f$ is bounded for fixed $\epsilon$. Applying this to both $w$ and $w^{-1}$ yields
\[
  \left(\frac{\esssup_{\Qzero/8}u_\epsilon}{\essinf_{\Qzero/8}u_\epsilon}\right)^{\beta_0}
  \le e^{C}.
\]
Since $\beta_0^{-1}\le CK$, letting $\epsilon\downarrow0$ gives \eqref{eq:1.4}, interpreted as a product inequality when the infimum is zero.

\section{A class beyond every \texorpdfstring{$L^{1+\delta}$}{L1+delta} condition}\label{sec:example}

The simple example in \cite[Section 6.1]{AADKM2026}, after the harmless replacement $a\mapsto1+a$ if needed, provides a scalar coefficient $a\ge1$ such that
\[
 a\in L^1(\Qzero),
 \qquad a\notin L^{1+\delta}(\Qzero)\quad\text{for every }\delta>0,
\]
while the maximal average at triadic depth $j$ obeys
\[
 \max_{P\in\T_j(\Qzero)}(a)_P\le C3^j. \tag{7.1}\label{eq:7.1}
\]
For the nonlinear quantities,
\[
 \Acal_s(a;\Qzero)
 \le C\sum_{j\ge0}3^{-sj}3^{j/p}<\infty
 \quad\text{whenever }s>\frac1p. \tag{7.2}\label{eq:7.2}
\]
Since $a\ge1$, $a^{-1/(p-1)}\le1$, and hence $\Bcal_t<\infty$ for every $t>0$.  The three restrictions
\[
 s>\frac1p,
 \qquad s+t<1,
 \qquad p(1-t)<d \tag{7.3}\label{eq:7.3}
\]
are simultaneously satisfiable for every $p>1$ and every $d\ge2$: choose
\[
 \frac1p<s<\min\left\{1,\frac dp\right\},
 \qquad
 \max\left\{0,1-\frac dp\right\}<t<1-s.
\]
Thus Theorem~\ref{thm:main} applies to explicit weights with no integrability gain above $L^1$.  This illustrates what a scale-sensitive criterion may capture, although the comparison with existing integrability criteria depends on the operator exponent and the dimension.

Two positioning remarks are useful.  First, every Muckenhoupt weight $a\in A_q$, $q<\infty$, satisfies a reverse H\"older inequality and therefore lies in $L^{1+\delta}_{\mathrm{loc}}$ for some $\delta>0$; the example above is consequently outside every Muckenhoupt class, hence outside the classical Fabes--Kenig--Serapioni framework \cite{FKS1982} and its standard nonlinear descendants.

For the nonlinear integrability theorem of Bella--Sch\"affner \cite[Thm.~1]{BellaSchaffner2022}, it is clearest to write $m$ for the operator exponent and $r,\tau$ for the coefficient-integrability exponents.  Their hypotheses are
\[
 r\in[1,\infty],\qquad \tau>\frac1{m-1},\qquad
 \frac1r+\frac1\tau<\frac{m}{d-1},
\]
with the upper ellipticity quantity in $L^r$ and the reciprocal lower ellipticity quantity in $L^\tau$.  For the scalar operator $-\operatorname{div}(a|Du|^{m-2}Du)$, both ellipticity quantities reduce to $a$.  In the example above, $a$ is known only to belong to $L^1$, whereas $a^{-1}\in L^\infty$; taking $r=1$ and $\tau=\infty$ reduces their condition to $m>d-1$.  Hence this example lies outside their hypotheses when $m\le d-1$, but inside them when $m>d-1$; in dimension two it lies inside for every $m>1$.  Their nonlinear result proves local boundedness, not the Harnack inequality proved here, so even in the latter range the conclusions are different.

Second, the estimate \eqref{eq:7.1} has been checked directly against the source: the proof of \cite[Prop.~6.1]{AADKM2026} defines $M_k$ as the supremum of local averages over \emph{all} intervals of length $3^{-k}$ and proves $M_k\le c(\alpha)3^{k}$, which dominates the triadic maxima used here.  The auxiliary shift $a\mapsto1+a$ matches their convention $a\ge\mathrm{I}_d$ in the examples, and their restriction $s>1/2$ at $p=2$ coincides with \eqref{eq:7.2}.

\section{A simultaneous endpoint example}\label{sec:two}
Here is an explicit coefficient with both $a$ and its dual outside every $L^{1+\delta}_{\rm loc}$. Fix $\gamma\in(0,\min\{d,ps,p't\})$. In a reference cube, let $E_n$ be the union of the depth-$n$ cells whose last $k_n=\lfloor\gamma n/d\rfloor$ triadic digits in each coordinate are all zero, and set
\[
 H=\sum_{n\ge1} n^{-2}3^{dk_n}\mathbf 1_{E_n}.
\]
The volume fraction of $E_n$ is $3^{-dk_n}$, so $H\in L^1$. For every $\delta>0$ its $(1+\delta)$-moment is bounded below by the single-term quantity $n^{-2(1+\delta)}3^{dk_n\delta}$ for each $n$, hence is infinite. On a depth-$j$ cell, the average of $3^{dk_n}\mathbf1_{E_n}$ is at most $3^{d\max(0,k_n+j-n)}$ for $j\le n$, and at most $3^{dk_n}$ for $j\ge n$. In both cases it is at most $3^{\gamma j}$: for $j\le n$ use $dk_n\le\gamma n$ and $\gamma<d$. Thus $\max_{P\in\T_j}(H)_P\le C3^{\gamma j}$.

Choose two disjoint triadic cubes $P_+,P_-$ of a fixed depth with closures inside $\Qzero/3$. On $P_+$ set $a=1+H$ using the affine pullback; on $P_-$ set $a=(1+H)^{-(p-1)}$ using the analogous pullback; elsewhere set $a=1$. Both $a$ and $a^{-1/(p-1)}$ have triadic maxima bounded by $C3^{\gamma j}$ (for depths below those of the two cubes use integrability and a fixed constant). Consequently $A_s,B_t<\infty$. Neither weight has any integrability gain on the interior containing the corresponding cube. In particular, the reciprocal $a^{-1}$ need not meet $L^\tau$ for any $\tau>1/(p-1)$, regardless of $d$ and $p$. This simultaneous example separates the coefficient hypothesis from the moment hypotheses of \cite{BellaSchaffner2022}, including ranges where the one-sided example of Section~\ref{sec:example} does not.

A further comparison is with the two-weight Harnack theory of \cite{CruzMoenNaibo2013}: this already yields exponential bounds under a lower $A_p$ weight and appropriate balance and doubling hypotheses. Our example cannot have a lower $A_p$ envelope $w\le a$ on an interior neighborhood of $P_-$, since $w^{-1/(p-1)}\in A_{p'}$ has a local reverse H\"older improvement and dominates $a^{-1/(p-1)}$. This comparison does not rule out every abstract weighted Poincar\'e framework.

\section{Comparison with other hypotheses}

\paragraph{Recent linear results.}
For the $p=2$ implication discussed above, the Rayleigh upper bound (2.33) of \cite{AADKM2026} holds for each of the admissible cones, in particular the subsolution cone. Armstrong--Avelin--Kuusi--Turpeinen \cite[Theorems A and C, and Theorem D(i)]{AAKT2026} replace spatial maxima by moments on simplices and reach the sharp linear coefficient-integrability range $1/r+1/q<2/(d-1)$ for $d\ge3$. The theorem here concerns the nonlinear operator and retains the maxima-based criterion. It does not claim optimality. Nystr\"om \cite[Theorem 3.7]{Nystrom2026} constructs a product-Cantor example satisfying a uniform linear coarse ellipticity condition with no comparable $A_2$ weight. His example has bounded inverse, whereas Section~\ref{sec:two} gives two failing higher moments for the coefficient criterion considered here. We do not assert that the two coarse hypotheses are equivalent.

\paragraph{The shell counterexample.}
In \cite[Theorem~2 and equation (17)]{BellaSchaffner2022}, write $\lambda_\theta(x)=\omega_\theta(|x'|)$. At an axis-centered triadic cell of side $3^{-j}$ choose an index $i$ with $4^{-i}$ comparable to $3^{-j}$ and small enough that both shells in (17) fit in the cross section. Each shell occupies a fixed fraction of the cell volume. Their respective amplitudes are
\[
 (i+1)^{(p-1)\theta}4^{-pi\theta},
 \qquad (i+1)^{-(p-1)(1-\theta)}4^{pi(1-\theta)}.
\]
Thus the level-$j$ maxima of the primal and dual roots are bounded below, respectively, by constants times
\[
 3^{(1-\theta)j}(1+j)^{-(p-1)(1-\theta)/p},
 \qquad 3^{\theta j}(1+j)^{-\theta/p'}.
\]
Finiteness would require at least $s\ge1-\theta$ and $t\ge\theta$, contradicting $s+t<1$. This only excludes this counterexample from our class; it does not improve the sharp range of their result on the scale of Lebesgue integrability.

\paragraph{An interface excluding direct Euclidean applications.}
Extend the example in Section~\ref{sec:two} in a third interior triadic cube, disjoint from $P_+$ and $P_-$. In local coordinates $x=(z,x')$ on the new cube set $a=z^{-\alpha_{\rm i}}$ for $z>0$ and $a=(-z)^{\beta_{\rm i}}$ for $z<0$, with $0<\alpha_{\rm i}<\min\{1,ps\}$ and $0<\beta_{\rm i}<\min\{p-1,pt\}$. This patch has primal and dual cell-average growth at most $C3^{\alpha_{\rm i} j}$ and $C3^{\beta_{\rm i} j/(p-1)}$: the integral of a one-sided decreasing power $y^{-\gamma}$ on an interval of length $L$ is at most $L^{1-\gamma}/(1-\gamma)$. The resulting root sums converge, and the original failures of higher integrability are unchanged.

For $B_r$ centered at $-r e_1$, its $a$-mass is at most $Cr^{d+\beta_{\rm i}}$, whereas $B_{2r}$ contains a subball of radius $r/4$ on the positive side with $a$-mass at least $cr^{d-\alpha_{\rm i}}$. For the dual measure interchange the sides; both doubling quotients diverge. Further, for a fixed nonconstant $\psi\in C_c^\infty(B(-e_1/2,1/8))$ the average absolute oscillation of $v_r(x)=\psi(x/r)$ in $B(0,r)$ is a positive constant. For every fixed dilation $b\ge1$ and small $r$, the right side of the Euclidean Poincar\'e inequality (2.9) in \cite[Section~3.1 and Theorem~3.5]{MRW2015}, with matrix $Q=a^{2/p}I$, is bounded by
\[
 Cr\left(\frac1{|B(0,br)|}\int_{B(0,br)}a|Dv_r|^p\right)^{1/p}
 \le C_b r^{\beta_{\rm i}/p}\longrightarrow0.
\]
Thus (2.9), a standing hypothesis for that theorem, fails for this Euclidean choice. For \cite[Theorem~5.7]{DiFazio2023}, the direct representation $(h,Q)=(a,I)$ fails (H2) for the Euclidean metric regardless of the choice of $m$, since $h\,dx$ is not doubling. For the direct choice $(h,Q,m)=(1,a^{2/p}I,1)$, condition (H3) fails: with $v=\|Q\|_{\mathrm{op}}^{p/2}=a$, there is no constant bounding $vh$ by $m$. These tests concern the indicated Euclidean representations, not arbitrary metrics or factorizations.

\section*{Use of generative AI}
\enlargethispage{1.5\baselineskip}
ChatGPT was used during development to draft and revise parts of the manuscript and to explore proof steps. ChatGPT and Claude were used to critique the arguments; Claude also provided a separate reconstruction of key proof steps. These checks do not constitute formal verification. The author takes responsibility for the proofs, claims and references.

\end{document}